\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb}
\usepackage{array,booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\gr}{\varphi}          % the golden ratio
\newcommand{\tot}{\phi}            % Euler's totient function
\newcommand{\abs}[1]{\lvert #1\rvert}

\title[Golden-ratio distances at rational angles]{Five colors suffice for golden-ratio distances at rational angles}
\author{River Himann}
\email{river@ennoia.ca}
\date{January 2, 2027}

\begin{document}

\begin{abstract}
Consider graphs drawn in the plane whose edges have lengths $1$ or $\gr=(1+\sqrt5)/2$. We prove that five colors suffice whenever, within each connected component, the directions of any two edges differ by a rational multiple of $\pi$. Consequently, any graph with these edge lengths requiring at least six colors contains two edges in a connected component whose directions differ by an irrational multiple of $\pi$. The proof extends Davidson's additive-coloring method for unit distances by constructing a map under which multiplication by $\gr$ corresponds to multiplication by $3$ modulo $5$. We also establish extensions to other edge lengths, the golden angle, and certain cyclotomic fields.
\end{abstract}

\maketitle

\section{Introduction}

The Hadwiger--Nelson problem asks how many colors the plane needs if points at distance $1$ must differ. Exoo and Ismailescu \cite{ExooIsmailescu} studied the version with two forbidden distances, $1$ and $d$. We take $d=\gr$, the golden ratio.

A regular pentagon with side $1$ has diagonals of length $\gr$, so its five corners need five colors. Huddleston showed that the whole plane needs at least six \cite{Huddleston,Parts}, and Parts \cite{Parts} gave a proof using only $31$ points. We ask which networks can force that sixth color, and we prove that every one of them must contain an irrational angle, meaning one that is not a rational fraction of a full turn.

A \emph{root of unity} is a complex number of length $1$ whose angle is a rational fraction of a full turn. Let $R$ be the set of all finite sums of roots of unity, with repeats and minus signs allowed.

\begin{theorem}\label{thm:main}
Join two points of $R$ whenever their distance is $\gr^k$ for some integer $k$. This graph has chromatic number exactly $5$.
\end{theorem}

\begin{theorem}\label{thm:networks}
Let $G$ be a graph drawn in the plane with every edge of length $1$ or $\gr$ (crossings allowed). Suppose that, within each connected piece, any two edge directions differ by a rational multiple of $\pi$. Then $G$ can be colored with five colors.
\end{theorem}

\begin{corollary}\label{cor:irrational}
Any graph with edge lengths $1$ and $\gr$ that needs six or more colors contains, within one connected piece, two edges whose directions differ by an irrational multiple of $\pi$.
\end{corollary}

\subsection*{Relation to earlier work}
The method is not new, and most of its ingredients are due to others.

\emph{The question.} In the Polymath16 discussion of 2018, Kenter \cite{Kenter} asked how many colors are needed for distance $1$ when all edge directions are rational multiples of $\pi$. Davidson \cite[Theorem~3.3 and Corollary~3.4]{Davidson} answered this: three colors always suffice. The same paper points out the consequence that a unit-distance graph needing four colors must contain an irrational angle. Theorem~\ref{thm:networks} and Corollary~\ref{cor:irrational} are the analogues for the two distances $1$ and $\gr$.

\emph{The method.} Davidson colors with an additive map from sums of roots of unity to $\Z/p$. The labels are chosen for each prime separately and multiplied together \cite[Lemmas~2.7 and~3.2]{Davidson}. For $20$th roots of unity, Davidson writes out such a map to $\Z/5$ that gives all fifth roots of unity the label $1$ \cite[Section~3.2]{Davidson}. Our map is built in the same way. The labels $1,1,3$ that we use for the prime $3$ give the sixth roots of unity the labels $1,2,1,4,3,4$, a pattern found by Gibbs \cite{Gibbs}, who studied additive colorings with values in $\Z/5$ in the same Polymath16 discussion. De Grey \cite{deGrey} suggested there that the algebraic approach be tried on regular pentagons and the distance $\gr$. Additive colorings of number-field planes go back at least to Fischer \cite{Fischer}.

\emph{What we add.} The labels can be chosen so that multiplying a point by $\gr$ multiplies its color by $3$ modulo $5$. This handles the second distance, and with it every power of $\gr$. We found no earlier statement of the results for $\gr$. Our search may have missed one. In particular, we have not been able to read the full text of \cite{Fischer} or of Huddleston's note \cite{Huddleston}, and we rely on the descriptions of Huddleston's proof in \cite{deGreyHuddleston,Parts}.

\section{Two facts about roots of unity}

Write $\zeta_n$ for the root of unity with angle $360^\circ/n$. The set $R$ is closed under addition, multiplication and complex conjugation. It also contains $\gr$ and $1/\gr$, because
\[
\gr=-(\zeta_5^2+\zeta_5^3),\qquad \gr^{-1}=\gr-1 .
\]

\begin{lemma}[Only the expected steps]\label{lem:steps}
If $x$ is in $R$ and $\abs{x}=\gr^k$ for an integer $k$, then $x=\gr^k u$ for some root of unity $u$.
\end{lemma}

\begin{proof}
Put $y=\gr^{-k}x$. Then $y$ is in $R$ and $\abs{y}=1$. Every element of $R$ is an algebraic integer lying in some cyclotomic field $\Q(\zeta_n)$. The symmetries $\sigma$ of that field commute with complex conjugation, so
\[
\abs{\sigma(y)}^2=\sigma(y)\,\overline{\sigma(y)}=\sigma(y\bar y)=\sigma(1)=1 .
\]
So $y$ is an algebraic integer all of whose conjugates have length $1$. By Kronecker's theorem \cite{Kronecker}, $y$ is a root of unity.
\end{proof}

\begin{lemma}[Where relations come from]\label{lem:relations}
Fix $n$. Every relation $\sum_j c_j\zeta_n^j=0$ with integer coefficients is a sum of rotated copies, with signs, of the relations
\[
1+\zeta_p+\zeta_p^2+\dots+\zeta_p^{p-1}=0\qquad(p\text{ prime},\ p\mid n).
\]
\end{lemma}

This is a classical theorem of R\'edei, de Bruijn and Schoenberg; see Lam and Leung \cite[Theorem~2.2]{LamLeung}. Here is a short proof.

\begin{proof}
Let $C_n$ be the cyclic group of order $n$ with generator $g$. Let $B$ be the group ring $\Z[C_n]$ modulo the ideal generated by the elements
\[
N_p=\sum_{k=0}^{p-1} g^{kn/p},\qquad p\mid n .
\]
Sending $g$ to $\zeta_n$ gives a map from $B$ onto $\Z[\zeta_n]$, and the lemma says that this map is one-to-one. Write $n$ as a product of prime powers $q=p^a$. Then $C_n$ is the product of the groups $C_q$. The element $N_p$ lies in the factor for $p$, where it equals $\Phi_q(g_q)$ for a generator $g_q$ of $C_q$ and the cyclotomic polynomial $\Phi_q$. So
\[
B\;\cong\;\bigotimes_{q}\Z[x]/(\Phi_q(x)),
\]
which is a free abelian group of rank $\prod_q\tot(q)=\tot(n)$, where $\tot$ is Euler's totient function. The ring $\Z[\zeta_n]$ is also free of rank $\tot(n)$. A map from one free abelian group onto another of the same finite rank is one-to-one.
\end{proof}

\section{Proof of the main results}

\begin{proposition}[The coloring rule]\label{prop:rule}
There is a map $f$ from $R$ to the whole numbers mod $5$ such that
\begin{enumerate}
\item[(1)] $f(x+y)=f(x)+f(y)$ for all $x,y$ in $R$;
\item[(2)] $f(u)\neq0$ for every root of unity $u$;
\item[(3)] $f(\gr x)=3f(x)$ for all $x$ in $R$.
\end{enumerate}
\end{proposition}

\begin{proof}
For each prime $p$, choose $p$ numbers that are nonzero mod $5$, start with $1$, and add up to $0$ mod $5$:
\begin{center}
\begin{tabular}{lll}
\toprule
Prime $p$ & Numbers $a(0),a(1),\dots,a(p-1)$ & Sum\\
\midrule
$2$ & $1,4$ & $5$\\
$3$ & $1,1,3$ & $5$\\
$5$ & $1,1,1,1,1$ & $5$\\
$7$ or more & $1,1,3$, then $1,4$ repeated $(p-3)/2$ times & a multiple of $5$\\
\bottomrule
\end{tabular}
\end{center}

\emph{Defining $f$ on roots of unity.} Every root of unity $u$ is, in exactly one way, a product of parts $u_{(p)}$, one for each prime $p$, where $u_{(p)}$ has order a power of $p$. All but finitely many parts equal $1$. Each part can be written in exactly one way as
\[
u_{(p)}=t\,\zeta_p^{\,k},\qquad 0\le k<p,\quad \text{angle of } t \text{ in } [0,360^\circ/p).
\]
Give this part the number $a(k)$ for the prime $p$. Let $f(u)$ be the product of these numbers over all primes. A part equal to $1$ gets the number $1$, so the product is finite. It is never $0$ mod $5$, which gives (2).

\emph{Extending $f$ to sums.} Set $f(\sum c_iu_i)=\sum c_if(u_i)$. This makes sense only if $f$ respects every relation among roots of unity. By Lemma~\ref{lem:relations}, it is enough to check the relations $u(1+\zeta_p+\dots+\zeta_p^{p-1})=0$. Multiplying $u$ by powers of $\zeta_p$ changes only the part for $p$, and its $k$ runs once through $0,1,\dots,p-1$. So the values of $f$ add up to a common factor times $a(0)+\dots+a(p-1)$, which is $0$ mod $5$. This gives (1).

\emph{The golden ratio.} For $p=5$ all five numbers are $1$, so multiplying $u$ by a power of $\zeta_5$ does not change $f(u)$. Therefore
\[
f(\gr u)=-f(\zeta_5^2u)-f(\zeta_5^3u)=-2f(u)=3f(u)\pmod 5 .
\]
By (1), the same holds for every $x$ in $R$, which gives (3).
\end{proof}

\begin{remark}
For $n$th roots of unity with $5\mid n$ and $3\nmid n$, one can use Davidson's own map \cite[Lemma~3.2]{Davidson} for the prime $5$ in place of $f$. It also gives equal labels to $u$ and $\zeta_5u$, so the last computation applies to it unchanged. Only the prime $3$ needs labels other than $\pm1$, since three labels $\pm1$ never add up to $0$ mod $5$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Give the point $x$ the color $f(x)$. Suppose $x$ and $y$ are joined, so $\abs{x-y}=\gr^k$. By Lemma~\ref{lem:steps}, $x-y=\gr^ku$ for a root of unity $u$. Then
\[
f(x)-f(y)=f(\gr^ku)=3^kf(u)\neq0\pmod 5,
\]
where $3^{-1}=2$ mod $5$ covers negative $k$. So joined points get different colors, and five colors are enough. Five are needed, because $R$ contains the corners $0$, $1$, $1+\zeta_5$, $1+\zeta_5+\zeta_5^2$ and $1+\zeta_5+\zeta_5^2+\zeta_5^3$ of a regular pentagon with side $1$ and diagonal $\gr$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:networks}]
Color each connected piece separately. Move the piece so that one corner is at $0$, and turn it so that one edge points along the positive real axis. By assumption every edge is now $u$ or $\gr u$ for a root of unity $u$. Each corner is reached from $0$ along edges, so it lies in $R$. Coloring the corners by $f$ gives the two ends of every edge different colors.
\end{proof}

Corollary~\ref{cor:irrational} is Theorem~\ref{thm:networks} read backwards.

\section{Example: the 31-point network}\label{sec:example}

Parts's network \cite{Parts} shows exactly where the irrational angle enters. It is two copies of a $16$-point network that share the point $A$ (Figure~\ref{fig:parts}). Takarashima \cite{Takarashima} studies its drawings and colorings in detail.

\begin{figure}[ht]
\centering
% The 16 points of one half: name/x/y/number in the circle
\def\halfpoints{%
  A/0/0/0, B/0/5.444/0, C/0.64/3.474/3, D/-1.676/2.722/3,
  E/1.676/2.722/2, F/-0.396/2.722/4, G/1.036/0.752/4, H/-0.64/3.474/2,
  I/-0.64/1.97/2, J/0.396/2.722/1, K/1.036/4.692/4, L/0/3.939/0,
  M/0/1.505/0, N/-1.036/4.692/1, O/0.64/1.97/3, P/-1.036/0.752/1}
% Links of length 1, then links of golden-ratio length
\def\shortlinks{%
  A/G, A/P, B/K, B/N, C/E, C/F, C/H, C/K, D/F, D/H, D/I, E/J, E/O, F/L,
  F/M, F/O, G/M, G/O, H/J, H/N, I/J, I/O, I/P, J/L, J/M, K/L, L/N, M/P}
\def\longlinks{%
  A/I, A/O, B/C, B/H, C/M, C/N, D/J, D/L, D/M, D/N, D/P, E/F, E/G, E/K,
  E/L, E/M, F/N, F/P, G/I, G/J, G/P, H/K, H/M, I/L, J/K, K/N, L/O, O/P}
\begin{tikzpicture}[
  one/.style={black!80,line width=0.6pt},
  gold/.style={black!35,line width=0.5pt},
  pt/.style={circle,draw=black,fill=white,line width=0.5pt,inner sep=0pt,minimum size=11pt,font=\scriptsize}]
\foreach \name/\px/\py/\num in \halfpoints {\coordinate (\name) at (\px,\py);}
\foreach \pa/\pb in \longlinks {\draw[gold] (\pa) -- (\pb);}
\foreach \pa/\pb in \shortlinks {\draw[one] (\pa) -- (\pb);}
\foreach \name/\px/\py/\num in \halfpoints {\node[pt] at (\name) {\num};}
\node[below=6pt] at (A) {$A$};
\node[above=6pt] at (B) {$B$};
\end{tikzpicture}%
\hspace{1.2cm}%
\begin{tikzpicture}[
  first/.style={black,line width=0.45pt},
  second/.style={black!40,line width=0.45pt},
  dot/.style={circle,inner sep=0pt,minimum size=3.6pt}]
\begin{scope}[rotate=6.751]
\foreach \name/\px/\py/\num in \halfpoints {\coordinate (L\name) at (\px,\py);}
\end{scope}
\begin{scope}[rotate=-6.751]
\foreach \name/\px/\py/\num in \halfpoints {\coordinate (R\name) at (\px,\py);}
\end{scope}
\foreach \pa/\pb in \longlinks {\draw[second] (R\pa) -- (R\pb);}
\foreach \pa/\pb in \shortlinks {\draw[second] (R\pa) -- (R\pb);}
\foreach \pa/\pb in \longlinks {\draw[first] (L\pa) -- (L\pb);}
\foreach \pa/\pb in \shortlinks {\draw[first] (L\pa) -- (L\pb);}
\foreach \name/\px/\py/\num in \halfpoints {\node[dot,draw=black!60,fill=white] at (R\name) {};}
\foreach \name/\px/\py/\num in \halfpoints {\node[dot,fill=black] at (L\name) {};}
\draw[black,line width=1.4pt] (LB) -- (RB);
\node[below=3pt] at (LA) {$A$};
\node[above=3pt] at (LB) {$B$};
\node[above=3pt] at (RB) {$B'$};
\end{tikzpicture}
\caption{The $31$-point network of Parts \cite{Parts}. Left: one half, colored by $f$. The number in each circle is the color of that point. Dark links have length $1$ and light links have length $\gr$. Right: both halves, one black and one gray, which share $A$. The thick link $BB'$ has length $1$.}\label{fig:parts}
\end{figure}

Each half has $56$ links, and they run in only five directions, $36^\circ$ apart. By Theorem~\ref{thm:networks}, five colors are enough for one half. In every five-coloring of a half, the points $A$ and $B$ match \cite{Parts}, and
\[
\abs{AB}^2=10+5\gr .
\]
The second half is turned about $A$ by the angle $\theta$ that puts $B$ and $B'$ at distance $1$. This forces a sixth color. So $\theta$ must be an irrational multiple of $\pi$: otherwise all $31$ points would lie in a copy of $R$, against Theorem~\ref{thm:main}. This can also be checked directly:
\[
2\cos\theta=2-\frac{1}{10+5\gr},\qquad \theta\approx13.502^\circ .
\]
If $\theta$ were a rational multiple of $\pi$, then $2\cos\theta$ would be an algebraic integer. But its minimal polynomial over the integers is $125x^2-475x+451$, whose leading coefficient is not $1$.

\section{Extensions}

\subsection{More edge lengths}

\begin{theorem}\label{thm:lengths}
Theorem~\ref{thm:networks} stays true if the edge lengths may be any positive numbers $a+b\gr$, with $a$ and $b$ integers (negative ones included), for which $a^2+ab-b^2$ is not a multiple of $5$.
\end{theorem}

This allows every power of $\gr$ and every whole number not divisible by $5$, all at once. It does not allow $\sqrt5=2\gr-1$.

\begin{proof}
Every edge is now $(a+b\gr)u$ for a root of unity $u$, and $f((a+b\gr)u)=(a+3b)f(u)$. Since $(a+3b)^2\equiv a^2+ab-b^2$ mod $5$, this is nonzero.
\end{proof}

\subsection{The sunflower angle}

The golden angle $\gamma=360^\circ/\gr^2\approx137.5^\circ$ is the typical turn between one sunflower seed and the next one to grow. It is an irrational multiple of $\pi$, but it does not help.

\begin{theorem}\label{thm:sunflower}
Theorem~\ref{thm:networks} stays true if, in each connected piece, any two edge directions differ by a rational multiple of $\pi$ plus an integer multiple of $\gamma$.
\end{theorem}

\begin{proof}
Let $t$ be the complex number of length $1$ with angle $\gamma$. Then
\[
t=e^{2\pi i/\gr^2}=(-1)^{3-\sqrt5},
\]
which is transcendental by the Gelfond--Schneider theorem. So the powers of $t$ are linearly independent over the algebraic numbers. Every finite sum $\sum x_mt^m$ with all $x_m$ in $R$ therefore determines its coefficients $x_m$, and $F(\sum x_mt^m)=\sum f(x_m)$ is well defined and additive. Place the piece as in the proof of Theorem~\ref{thm:networks}. Each edge is now $ut^m$ or $\gr ut^m$, and $F$ takes the nonzero value $f(u)$ or $3f(u)$ on it.
\end{proof}

Replacing a transcendental direction by $1$ in this way is also due to Davidson \cite[remark on adjoining a transcendental direction, Section~3.1]{Davidson}. The proof uses only that $t$ is transcendental. So one extra angle can force a sixth color only if its complex number $t$ satisfies a polynomial equation with integer coefficients, as the $13.5^\circ$ turn in Section~\ref{sec:example} does.

\subsection{Whole coordinate fields}

\begin{theorem}\label{thm:fields}
Let $K$ be the cyclotomic field $\Q(\zeta_m)$, where $m=5^k$ or $m=3\cdot5^k$ with $k\ge1$. Join two points of $K$ whenever their distance is an integer power of $\gr$. This graph has chromatic number exactly $5$.
\end{theorem}

Here the links can run in infinitely many directions at irrational angles to each other. One example is the direction of $(2+\zeta_5)/(2+\zeta_5^{-1})$.

\begin{proof}
The prime $5$ has exactly one prime $P$ above it in $K$. Let $O$ be the ring of elements of $K$ with no $P$ in the denominator, and let $F=O/P$. If $m=5^k$, then $F$ has $5$ elements. If $m=3\cdot5^k$, then $F$ has $25$ elements and $F=\{a+b\omega\}$, where $\omega$ is the image of $\zeta_3$, $a$ and $b$ are mod $5$, and $\omega^2=-1-\omega$. Because $P$ is the only prime above $5$, complex conjugation preserves $P$ and acts on $F$. It acts trivially in the first case. In the second it sends $\omega$ to $\omega^2=\omega^5$, so it is the map $r\mapsto r^5$.

Let $z$ in $K$ have length $1$. Then $z$ and its conjugate contain $P$ to the same power, and their product is $1$, so that power is $0$. Hence $z$ is in $O$ and its image $r$ in $F$ is not $0$. In the first case $r^2=1$, so $r=\pm1$. In the second case $r^6=1$, so $r$ is one of $\pm1,\pm\omega,\pm\omega^2$.

Define an additive map $h$ from $F$ to the whole numbers mod $5$ by $h(a)=a$ in the first case and $h(a+b\omega)=a+b$ in the second. Then $h(\pm1)=\pm1$, $h(\pm\omega)=\pm1$ and $h(\pm\omega^2)=\mp2$, so $h(r)\neq0$. Also $\zeta_5$ has image $1$, so $\gr$ has image $-2=3$.

If two points of $K$ are at distance $\gr^j$, their difference is $\gr^jz$ with $\abs{z}=1$. So the difference lies in $O$, and $h$ sends its image to $3^jh(r)\neq0$. Now choose one representative in each coset of $O$ in $K$, and color a point $x$ with representative $x_0$ by $h(x-x_0 \bmod P)$. Joined points lie in the same coset and get different colors. The pentagon again shows that five colors are needed.
\end{proof}

Reducing modulo a prime in this way is a known technique. With the prime $3$ it gives three colors for distance $1$ on $\Q(\zeta_9)$ \cite{MathWorldUDG}. The proof above fails for $\Q(\zeta_{20})$, because $(2+i)/(2-i)=(3+4i)/5$ has length $1$ but has a $5$ in its denominator.

\section{Computer checks}

The proofs above do not depend on a computer. We ran the checks in Table~\ref{tab:checks} to look for mistakes in them, and found none. Every distance was confirmed with exact whole-number arithmetic, not decimals.

\begin{table}[ht]
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}}
\toprule
Check & What was tested & Result\\
\midrule
The rule $f$ respects every relation & Every $n$ from $1$ to $1{,}200$, with the relations computed separately from the proof & $0$ failures in $720{,}600$\\
\addlinespace
No unexpected steps (Lemma~\ref{lem:steps}) & $27.3$ million points, for $23$ values of $n$ & None found\\
\addlinespace
Networks at rational angles, all pairs measured & $16$ networks, $267{,}476$ links, some using $\gr^{-4}$ to $\gr^{4}$ & $0$ clashes\\
\addlinespace
A solver that does not know the rule & $270$ dense networks at rational angles, $509{,}862$ links & Five colors always enough\\
\addlinespace
The same solver on networks containing the $31$-point network & $30$ networks & Five colors always fail, as they should\\
\addlinespace
The $31$-point network, all colorings listed & Every five-coloring of one half, then of the whole & $A$ and $B$ always match; the whole has none\\
\addlinespace
Golden angle added (Theorem~\ref{thm:sunflower}) & $12{,}000$ points, $12{,}990$ links & $0$ clashes\\
\addlinespace
Whole fields (Theorem~\ref{thm:fields}) & $2{,}260$ numbers of length $1$, then $8{,}000$ points with $10{,}880$ links & $0$ clashes\\
\addlinespace
Deliberate mistakes & Wrong numbers for $p=3$ and $p=7$, the excluded length $\sqrt5$, random colors & All detected\\
\bottomrule
\end{tabular}
\vspace{6pt}
\caption{Computer checks.}\label{tab:checks}
\end{table}

Exact arithmetic matters here. In the networks at rational angles, $13$ pairs had a distance within $0.0000001$ of $1$ or a power of $\gr$ without being equal to it. Three of those pairs share a color, which is allowed.

\section{Limits and open questions}

These results do not change the known bounds for the whole plane. They say where a sixth color can come from. An irrational angle is needed, but Theorems~\ref{thm:sunflower} and~\ref{thm:fields} show that having one is not enough.

Two preprints released by OpenAI in 2026 concern distance $1$ alone. The first \cite{OpenAIsix} says that five colors are not enough for the plane, and the second \cite{OpenAIseven} says that six are not enough either. As far as we know, neither has been refereed. If the second is right, distances $1$ and $\gr$ together also need at least seven colors. Corollary~\ref{cor:irrational} would then apply to every network that proves it.

\begin{itemize}
\item Is there a network with coordinates in $\Q(\zeta_{20})$ that needs six colors? This is the first case that the proof of Theorem~\ref{thm:fields} does not reach.
\item Which algebraic angles, added to the rational ones, force a sixth color?
\item Is there a network with edge lengths $1$ and $\gr$ that needs six colors and has fewer than $31$ points? For other pairs of lengths, Shukla \cite{Shukla} reports examples with $26$ and $30$ points.
\end{itemize}

\section*{Author's role and use of AI}

The author formulated the research problem, developed the golden-ratio approach, and conducted the computational tests. The author reviewed the relevant literature and the complete manuscript. Claude, an AI model developed by Anthropic, assisted with formatting and editing the final manuscript.

\end{document}